\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{
  pdftitle={A cubic system with three algebraic limit cycles},
  pdfauthor={Peter Graham}
}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\Div}{div}

\title{A cubic system with three algebraic limit cycles}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We give an explicit planar polynomial differential system of degree three with three
algebraic limit cycles. They lie on one irreducible invariant curve of degree five, and the
divergence has a positive integral over a period of each. Llibre, Ram\'irez and Sadovskaia conjectured that the maximum number of algebraic
limit cycles in degree $n$ is $1+(n-1)(n-2)/2$. This is two for cubic systems, so the
conjecture fails in degree three. The example concerns degree three only, and the maximum for cubic
systems remains unknown. The theorem and its corollary are checked in Lean.

This work has not yet been reviewed by experts. The proofs, computations, code, Lean
formalization and text were produced by AI models from OpenAI and Anthropic, working under
the author's direction.
\end{abstract}
\medskip


\section{Introduction}

A limit cycle of a planar polynomial system is \emph{algebraic} if it lies on an irreducible
invariant algebraic curve. Llibre, Ram\'irez and Sadovskaia \cite{LRS10} proved that a system
of degree $n$ all of whose irreducible invariant curves are generic has at most $1+(n-1)(n-2)/2$ algebraic
limit cycles if $n$ is even, and at most $(n-1)(n-2)/2$ if $n$ is odd. They conjectured that
$1+(n-1)(n-2)/2$ is the maximum for all systems of degree $n$. Zhang \cite[Theorem~1.1]{Z} proved the same
bounds when every invariant curve, taken with the line at infinity, is nodal. For $n=3$ both theorems allow
at most one algebraic limit cycle, while the conjectured maximum is two. Cubic systems with two algebraic limit
cycles are known \cite{LRS11,LZ}, and they lie outside both theorems. Llibre and Zhang
\cite[Open problems~2 and~3]{LZ} and Llibre \cite{L} state the cubic bound or the general formula as open,
and two is still the lower bound for cubic systems quoted by Plesa, Erban, Gasull and Craciun \cite{PEGC}.

A related conjecture of Zhang \cite{Z} gives the bounds of his theorem for foliations whose invariant curves
contain no dicritical singularities. That is at most one limit cycle in degree three, and Anand \cite{A} announces a
foliation of degree three with two. Here the degree is that of the foliation, and the corresponding planar
system may have degree four.

We show that a cubic system can have three algebraic limit cycles.

Write $q=x^2-1$ and $h=17(3x+1)/20000$, and let $C$ be the curve $f=0$, where
\[
  f=y^3+xqy^2+q^2\Bigl(h+\frac{y}{10}\Bigr).
\]
Consider the system $x'=P$, $y'=Q$ with
\begin{equation}\label{eq:system}
\begin{aligned}
  P&=-xy^2-q\Bigl(3h+\frac{y}{5}\Bigr),\\
  Q&=-3y^3+2xy^2+2q\Bigl(h+\frac{y}{10}\Bigr)-4xy\Bigl(h+\frac{y}{10}\Bigr)-\frac{51}{20000}\,qy .
\end{aligned}
\end{equation}
Let $\Gamma_1$, $\Gamma_2$, $\Gamma_3$ be the parts of $C$ in the three regions
\begin{align*}
  R_1&:\ -13.6\le x\le -3.5,\quad |y+0.051x+0.01905|\le 0.045,\\
  R_2&:\ -0.995\le x\le -0.64,\quad -0.26\le y\le -0.01,\\
  R_3&:\ 0.67\le x\le 0.98,\quad 0.02\le y\le 0.25 .
\end{align*}

\begin{theorem}\label{thm:main}
The system \eqref{eq:system} has degree three, and $f$ is an irreducible polynomial of degree five
whose zero set is invariant. The sets $\Gamma_1$, $\Gamma_2$ and $\Gamma_3$ are pairwise disjoint
limit cycles of \eqref{eq:system}. Over every period of a solution that runs along one of them,
\[
  \int\Div(P,Q)\,dt=2\int\frac{x'}{y}\,dt>0 .
\]
\end{theorem}

The three limit cycles are drawn in Figure~\ref{fig:ovals}, each inside the region that defines it.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
\draw[gray] (0.000,2.639) -- (3.600,0.000) -- (3.600,0.461) -- (0.000,3.100) -- cycle;
\draw[thin] (0.356,2.724) -- (0.259,2.778);
\draw[thin] (0.259,2.778) -- (0.160,2.828);
\draw[thin] (0.160,2.828) -- (0.056,2.859);
\draw[thin] (0.056,2.859) -- (0.094,2.770);
\draw[thin] (0.094,2.770) -- (0.171,2.690);
\draw[thin] (0.171,2.690) -- (0.251,2.614);
\draw[thin] (0.251,2.614) -- (0.334,2.540);
\draw[thin] (0.334,2.540) -- (0.418,2.468);
\draw[thin] (0.418,2.468) -- (0.502,2.397);
\draw[thin] (0.502,2.397) -- (0.587,2.326);
\draw[thin] (0.587,2.326) -- (0.673,2.256);
\draw[thin] (0.673,2.256) -- (0.759,2.187);
\draw[thin] (0.759,2.187) -- (0.846,2.118);
\draw[thin] (0.846,2.118) -- (0.933,2.050);
\draw[thin] (0.933,2.050) -- (1.020,1.982);
\draw[thin] (1.020,1.982) -- (1.108,1.914);
\draw[thin] (1.108,1.914) -- (1.196,1.847);
\draw[thin] (1.196,1.847) -- (1.284,1.780);
\draw[thin] (1.284,1.780) -- (1.372,1.713);
\draw[thin] (1.372,1.713) -- (1.461,1.647);
\draw[thin] (1.461,1.647) -- (1.550,1.581);
\draw[thin] (1.550,1.581) -- (1.639,1.515);
\draw[thin] (1.639,1.515) -- (1.728,1.450);
\draw[thin] (1.728,1.450) -- (1.817,1.384);
\draw[thin] (1.817,1.384) -- (1.907,1.320);
\draw[thin] (1.907,1.320) -- (1.997,1.255);
\draw[thin] (1.997,1.255) -- (2.087,1.190);
\draw[thin] (2.087,1.190) -- (2.177,1.126);
\draw[thin] (2.177,1.126) -- (2.267,1.063);
\draw[thin] (2.267,1.063) -- (2.358,0.999);
\draw[thin] (2.358,0.999) -- (2.449,0.936);
\draw[thin] (2.449,0.936) -- (2.540,0.873);
\draw[thin] (2.540,0.873) -- (2.631,0.810);
\draw[thin] (2.631,0.810) -- (2.722,0.748);
\draw[thin] (2.722,0.748) -- (2.814,0.686);
\draw[thin] (2.814,0.686) -- (2.906,0.625);
\draw[thin] (2.906,0.625) -- (2.999,0.564);
\draw[thin] (2.999,0.564) -- (3.092,0.504);
\draw[thin] (3.092,0.504) -- (3.185,0.445);
\draw[thin] (3.185,0.445) -- (3.280,0.387);
\draw[thin] (3.280,0.387) -- (3.375,0.331);
\draw[thin] (3.375,0.331) -- (3.473,0.279);
\draw[thin] (3.473,0.279) -- (3.576,0.245);
\draw[thin] (3.576,0.245) -- (3.534,0.335);
\draw[thin] (3.534,0.335) -- (3.458,0.416);
\draw[thin] (3.458,0.416) -- (3.379,0.493);
\draw[thin] (3.379,0.493) -- (3.298,0.569);
\draw[thin] (3.298,0.569) -- (3.216,0.642);
\draw[thin] (3.216,0.642) -- (3.132,0.715);
\draw[thin] (3.132,0.715) -- (3.048,0.787);
\draw[thin] (3.048,0.787) -- (2.963,0.858);
\draw[thin] (2.963,0.858) -- (2.878,0.928);
\draw[thin] (2.878,0.928) -- (2.792,0.998);
\draw[thin] (2.792,0.998) -- (2.706,1.067);
\draw[thin] (2.706,1.067) -- (2.619,1.136);
\draw[thin] (2.619,1.136) -- (2.532,1.204);
\draw[thin] (2.532,1.204) -- (2.444,1.272);
\draw[thin] (2.444,1.272) -- (2.357,1.340);
\draw[thin] (2.357,1.340) -- (2.269,1.407);
\draw[thin] (2.269,1.407) -- (2.180,1.474);
\draw[thin] (2.180,1.474) -- (2.092,1.540);
\draw[thin] (2.092,1.540) -- (2.003,1.606);
\draw[thin] (2.003,1.606) -- (1.914,1.672);
\draw[thin] (1.914,1.672) -- (1.825,1.737);
\draw[thin] (1.825,1.737) -- (1.735,1.802);
\draw[thin] (1.735,1.802) -- (1.645,1.867);
\draw[thin] (1.645,1.867) -- (1.555,1.931);
\draw[thin] (1.555,1.931) -- (1.465,1.995);
\draw[thin] (1.465,1.995) -- (1.375,2.059);
\draw[thin] (1.375,2.059) -- (1.284,2.122);
\draw[thin] (1.284,2.122) -- (1.193,2.185);
\draw[thin] (1.193,2.185) -- (1.102,2.247);
\draw[thin] (1.102,2.247) -- (1.010,2.309);
\draw[thin] (1.010,2.309) -- (0.918,2.371);
\draw[thin] (0.918,2.371) -- (0.826,2.432);
\draw[thin] (0.826,2.432) -- (0.733,2.492);
\draw[thin] (0.733,2.492) -- (0.640,2.552);
\draw[thin] (0.640,2.552) -- (0.546,2.611);
\draw[thin] (0.546,2.611) -- (0.451,2.668);
\draw[thin] (0.451,2.668) -- (0.356,2.724);
\node at (2.20,2.40) {$\Gamma_1$};
\node[below] at (0.00,-0.05) {$-13.6$};
\node[below] at (3.60,-0.05) {$-3.5$};
\node[left] at (0.00,0.12) {$0.11$};
\node[left] at (0.00,2.98) {$0.72$};
\draw[gray] (5.350,0.000) -- (8.950,0.000) -- (8.950,3.100) -- (5.350,3.100) -- cycle;
\draw[thin] (8.522,0.216) -- (8.623,0.283);
\draw[thin] (8.623,0.283) -- (8.712,0.366);
\draw[thin] (8.712,0.366) -- (8.785,0.463);
\draw[thin] (8.785,0.463) -- (8.841,0.571);
\draw[thin] (8.841,0.571) -- (8.877,0.687);
\draw[thin] (8.877,0.687) -- (8.893,0.807);
\draw[thin] (8.893,0.807) -- (8.889,0.928);
\draw[thin] (8.889,0.928) -- (8.867,1.048);
\draw[thin] (8.867,1.048) -- (8.829,1.163);
\draw[thin] (8.829,1.163) -- (8.777,1.273);
\draw[thin] (8.777,1.273) -- (8.715,1.377);
\draw[thin] (8.715,1.377) -- (8.642,1.475);
\draw[thin] (8.642,1.475) -- (8.563,1.567);
\draw[thin] (8.563,1.567) -- (8.478,1.653);
\draw[thin] (8.478,1.653) -- (8.387,1.734);
\draw[thin] (8.387,1.734) -- (8.293,1.811);
\draw[thin] (8.293,1.811) -- (8.195,1.883);
\draw[thin] (8.195,1.883) -- (8.095,1.952);
\draw[thin] (8.095,1.952) -- (7.993,2.017);
\draw[thin] (7.993,2.017) -- (7.888,2.080);
\draw[thin] (7.888,2.080) -- (7.782,2.139);
\draw[thin] (7.782,2.139) -- (7.675,2.196);
\draw[thin] (7.675,2.196) -- (7.566,2.251);
\draw[thin] (7.566,2.251) -- (7.457,2.303);
\draw[thin] (7.457,2.303) -- (7.347,2.354);
\draw[thin] (7.347,2.354) -- (7.235,2.403);
\draw[thin] (7.235,2.403) -- (7.124,2.451);
\draw[thin] (7.124,2.451) -- (7.011,2.497);
\draw[thin] (7.011,2.497) -- (6.898,2.542);
\draw[thin] (6.898,2.542) -- (6.785,2.586);
\draw[thin] (6.785,2.586) -- (6.671,2.629);
\draw[thin] (6.671,2.629) -- (6.558,2.671);
\draw[thin] (6.558,2.671) -- (6.443,2.713);
\draw[thin] (6.443,2.713) -- (6.329,2.754);
\draw[thin] (6.329,2.754) -- (6.214,2.795);
\draw[thin] (6.214,2.795) -- (6.100,2.835);
\draw[thin] (6.100,2.835) -- (5.985,2.875);
\draw[thin] (5.985,2.875) -- (5.871,2.916);
\draw[thin] (5.871,2.916) -- (5.756,2.957);
\draw[thin] (5.756,2.957) -- (5.642,2.999);
\draw[thin] (5.642,2.999) -- (5.529,3.043);
\draw[thin] (5.529,3.043) -- (5.414,3.078);
\draw[thin] (5.414,3.078) -- (5.441,2.968);
\draw[thin] (5.441,2.968) -- (5.493,2.858);
\draw[thin] (5.493,2.858) -- (5.546,2.749);
\draw[thin] (5.546,2.749) -- (5.601,2.641);
\draw[thin] (5.601,2.641) -- (5.657,2.533);
\draw[thin] (5.657,2.533) -- (5.714,2.426);
\draw[thin] (5.714,2.426) -- (5.772,2.319);
\draw[thin] (5.772,2.319) -- (5.831,2.213);
\draw[thin] (5.831,2.213) -- (5.892,2.107);
\draw[thin] (5.892,2.107) -- (5.953,2.003);
\draw[thin] (5.953,2.003) -- (6.016,1.899);
\draw[thin] (6.016,1.899) -- (6.081,1.796);
\draw[thin] (6.081,1.796) -- (6.146,1.693);
\draw[thin] (6.146,1.693) -- (6.213,1.592);
\draw[thin] (6.213,1.592) -- (6.282,1.492);
\draw[thin] (6.282,1.492) -- (6.353,1.393);
\draw[thin] (6.353,1.393) -- (6.425,1.295);
\draw[thin] (6.425,1.295) -- (6.499,1.199);
\draw[thin] (6.499,1.199) -- (6.575,1.104);
\draw[thin] (6.575,1.104) -- (6.653,1.011);
\draw[thin] (6.653,1.011) -- (6.734,0.920);
\draw[thin] (6.734,0.920) -- (6.816,0.831);
\draw[thin] (6.816,0.831) -- (6.902,0.745);
\draw[thin] (6.902,0.745) -- (6.990,0.661);
\draw[thin] (6.990,0.661) -- (7.081,0.580);
\draw[thin] (7.081,0.580) -- (7.175,0.504);
\draw[thin] (7.175,0.504) -- (7.273,0.431);
\draw[thin] (7.273,0.431) -- (7.374,0.364);
\draw[thin] (7.374,0.364) -- (7.478,0.302);
\draw[thin] (7.478,0.302) -- (7.586,0.247);
\draw[thin] (7.586,0.247) -- (7.698,0.199);
\draw[thin] (7.698,0.199) -- (7.814,0.161);
\draw[thin] (7.814,0.161) -- (7.932,0.134);
\draw[thin] (7.932,0.134) -- (8.053,0.119);
\draw[thin] (8.053,0.119) -- (8.174,0.119);
\draw[thin] (8.174,0.119) -- (8.294,0.134);
\draw[thin] (8.294,0.134) -- (8.411,0.167);
\draw[thin] (8.411,0.167) -- (8.522,0.216);
\node at (7.15,1.55) {$\Gamma_2$};
\node[below] at (5.35,-0.05) {$-0.995$};
\node[below] at (8.95,-0.05) {$-0.64$};
\node[left] at (5.35,0.12) {$-0.26$};
\node[left] at (5.35,2.98) {$-0.01$};
\draw[gray] (10.700,0.000) -- (14.300,0.000) -- (14.300,3.100) -- (10.700,3.100) -- cycle;
\draw[thin] (12.145,2.760) -- (12.037,2.815);
\draw[thin] (12.037,2.815) -- (11.926,2.863);
\draw[thin] (11.926,2.863) -- (11.813,2.903);
\draw[thin] (11.813,2.903) -- (11.696,2.934);
\draw[thin] (11.696,2.934) -- (11.577,2.954);
\draw[thin] (11.577,2.954) -- (11.457,2.962);
\draw[thin] (11.457,2.962) -- (11.336,2.955);
\draw[thin] (11.336,2.955) -- (11.218,2.932);
\draw[thin] (11.218,2.932) -- (11.104,2.891);
\draw[thin] (11.104,2.891) -- (11.000,2.832);
\draw[thin] (11.000,2.832) -- (10.908,2.753);
\draw[thin] (10.908,2.753) -- (10.834,2.658);
\draw[thin] (10.834,2.658) -- (10.782,2.550);
\draw[thin] (10.782,2.550) -- (10.753,2.433);
\draw[thin] (10.753,2.433) -- (10.748,2.312);
\draw[thin] (10.748,2.312) -- (10.764,2.193);
\draw[thin] (10.764,2.193) -- (10.799,2.078);
\draw[thin] (10.799,2.078) -- (10.848,1.967);
\draw[thin] (10.848,1.967) -- (10.909,1.864);
\draw[thin] (10.909,1.864) -- (10.980,1.766);
\draw[thin] (10.980,1.766) -- (11.058,1.674);
\draw[thin] (11.058,1.674) -- (11.142,1.587);
\draw[thin] (11.142,1.587) -- (11.230,1.505);
\draw[thin] (11.230,1.505) -- (11.323,1.427);
\draw[thin] (11.323,1.427) -- (11.419,1.354);
\draw[thin] (11.419,1.354) -- (11.517,1.284);
\draw[thin] (11.517,1.284) -- (11.617,1.217);
\draw[thin] (11.617,1.217) -- (11.719,1.152);
\draw[thin] (11.719,1.152) -- (11.823,1.091);
\draw[thin] (11.823,1.091) -- (11.928,1.032);
\draw[thin] (11.928,1.032) -- (12.034,0.974);
\draw[thin] (12.034,0.974) -- (12.142,0.919);
\draw[thin] (12.142,0.919) -- (12.250,0.865);
\draw[thin] (12.250,0.865) -- (12.359,0.813);
\draw[thin] (12.359,0.813) -- (12.468,0.762);
\draw[thin] (12.468,0.762) -- (12.578,0.713);
\draw[thin] (12.578,0.713) -- (12.689,0.664);
\draw[thin] (12.689,0.664) -- (12.800,0.617);
\draw[thin] (12.800,0.617) -- (12.911,0.570);
\draw[thin] (12.911,0.570) -- (13.023,0.524);
\draw[thin] (13.023,0.524) -- (13.134,0.479);
\draw[thin] (13.134,0.479) -- (13.247,0.434);
\draw[thin] (13.247,0.434) -- (13.359,0.390);
\draw[thin] (13.359,0.390) -- (13.471,0.346);
\draw[thin] (13.471,0.346) -- (13.584,0.302);
\draw[thin] (13.584,0.302) -- (13.696,0.258);
\draw[thin] (13.696,0.258) -- (13.808,0.214);
\draw[thin] (13.808,0.214) -- (13.921,0.170);
\draw[thin] (13.921,0.170) -- (14.033,0.126);
\draw[thin] (14.033,0.126) -- (14.146,0.083);
\draw[thin] (14.146,0.083) -- (14.262,0.061);
\draw[thin] (14.262,0.061) -- (14.248,0.173);
\draw[thin] (14.248,0.173) -- (14.197,0.282);
\draw[thin] (14.197,0.282) -- (14.142,0.389);
\draw[thin] (14.142,0.389) -- (14.085,0.496);
\draw[thin] (14.085,0.496) -- (14.026,0.601);
\draw[thin] (14.026,0.601) -- (13.966,0.706);
\draw[thin] (13.966,0.706) -- (13.904,0.810);
\draw[thin] (13.904,0.810) -- (13.842,0.913);
\draw[thin] (13.842,0.913) -- (13.778,1.015);
\draw[thin] (13.778,1.015) -- (13.713,1.117);
\draw[thin] (13.713,1.117) -- (13.647,1.218);
\draw[thin] (13.647,1.218) -- (13.579,1.318);
\draw[thin] (13.579,1.318) -- (13.510,1.417);
\draw[thin] (13.510,1.417) -- (13.439,1.515);
\draw[thin] (13.439,1.515) -- (13.367,1.611);
\draw[thin] (13.367,1.611) -- (13.294,1.707);
\draw[thin] (13.294,1.707) -- (13.218,1.801);
\draw[thin] (13.218,1.801) -- (13.141,1.894);
\draw[thin] (13.141,1.894) -- (13.062,1.986);
\draw[thin] (13.062,1.986) -- (12.982,2.075);
\draw[thin] (12.982,2.075) -- (12.899,2.163);
\draw[thin] (12.899,2.163) -- (12.813,2.248);
\draw[thin] (12.813,2.248) -- (12.726,2.331);
\draw[thin] (12.726,2.331) -- (12.636,2.412);
\draw[thin] (12.636,2.412) -- (12.543,2.489);
\draw[thin] (12.543,2.489) -- (12.448,2.563);
\draw[thin] (12.448,2.563) -- (12.350,2.634);
\draw[thin] (12.350,2.634) -- (12.249,2.699);
\draw[thin] (12.249,2.699) -- (12.145,2.760);
\node at (12.50,1.55) {$\Gamma_3$};
\node[below] at (10.70,-0.05) {$0.67$};
\node[below] at (14.30,-0.05) {$0.98$};
\node[left] at (10.70,0.12) {$0.02$};
\node[left] at (10.70,2.98) {$0.25$};
\end{tikzpicture}
\caption{The limit cycles in the regions $R_1$, $R_2$ and $R_3$ (gray), each drawn
to its own scale. The numbers give the ranges of $x$ and $y$, rounded for $R_1$.}
\label{fig:ovals}
\end{figure}

\begin{corollary}\label{cor:bound}
\textup{(i)} It is false that every cubic system has at most two algebraic limit cycles.

\textup{(ii)} For $n=3$, the maximum number of algebraic limit cycles of a system of degree $n$ is
not $1+(n-1)(n-2)/2$.
\end{corollary}

\begin{lemma}\label{lem:singular}
At $(1,0)$ and at $(-1,0)$ the curve $C$ is singular and the Hessian determinant of $f$ is zero.
\end{lemma}

Zhang's theorem \cite[Theorem~1.1]{Z} assumes that the system ``has only nodal invariant algebraic curves
taking into account the line at infinity''. A curve $S$ is nodal there if ``at any singularity of $S$ there are
exactly two branches of $S$ which intersect transversally''. At such a singularity the Hessian determinant of
a squarefree equation of $S$ is not zero \cite[Problem~3.4]{F}. Indeed, near the point the equation is a product
$\phi\psi$, where $\phi$ and $\psi$ vanish at the point and have independent gradients, and the determinant there
is $-(\phi_x\psi_y-\phi_y\psi_x)^2$. Lean proves the Hessian determinant is zero, so Zhang's theorem does not apply to
\eqref{eq:system}.

\section{Proof}

In $f$, as a cubic in $y$, the coefficient of $y^2$ is $xq$ and the lower coefficients are divisible by $q^2$.
So $q$ divides $yf_y-3f$. It also divides $2f-yf_x$: there the coefficient of $y^3$ is $2-(xq)'=-3q$, and
the lower ones are divisible by $q$. Both quotients have degree three, and they give the system.

\begin{lemma}\label{lem:identities}
Let $K=647x^2/4000+14xy/5-51x/5000-9y^2-3847/20000$. Then
\begin{gather*}
  qP=yf_y-3f,\qquad qQ=2f-yf_x,\qquad qK=2f_y-3f_x,\\
  Pf_x+Qf_y=Kf,\qquad yK=2P+3Q,\qquad yq\,(\Div(P,Q)-K)=qQ-2xyP-2f .
\end{gather*}
\end{lemma}

The next lemma isolates a limit cycle without a return map. For vectors in the plane let $(a,b)\wedge(c,d)=ad-bc$.

\begin{lemma}\label{lem:criterion}
Let $X$ be a $C^1$ vector field on the plane, $f$ a $C^1$ function and $K$ a continuous function with
$X\cdot\nabla f=Kf$. Let $R$ be a compact convex set, and let $\Gamma$ be the set of points of $R$ with
$f=0$. Suppose that $\Gamma$ is nonempty and lies in the interior of $R$, and that there are a point
$c\in R$, a real number $\sigma$ and a $C^1$ function $W$ such that, for every $p\in\Gamma$,
\[
  (p-c)\wedge X(p)>0,\qquad \sigma\,\nabla f(p)\cdot(p-c)>0,\qquad K(p)+X(p)\cdot\nabla W(p)>0 .
\]
Then $\Gamma$ is a limit cycle of $X$, and $\int_0^TK(\gamma(t))\,dt>0$ for every solution $\gamma$ in
$\Gamma$ and every $T>0$ with $\gamma(T)=\gamma(0)$.
\end{lemma}

\begin{proof}
Since $f$ satisfies a linear equation along solutions and $\Gamma$ is a compact subset of the interior
of $R$, solutions that start in $\Gamma$ stay in it, and so exist for all time because $\Gamma$ is compact. By the second inequality $f$ crosses zero in one
direction along each ray from $c$, so each ray meets $\Gamma$ at most once. By the first, the polar
angle about $c$ increases along a solution in $\Gamma$ at a rate bounded below. The solution therefore
returns to its starting point after one turn, having met every ray, and $\Gamma$ is a periodic orbit.

Along solutions, $f^2e^{2W}$ has derivative $2(K+X\cdot\nabla W)f^2e^{2W}$. Near $\Gamma$ this is
positive where $f\ne0$, so a periodic orbit near $\Gamma$ lies in $f=0$, hence in $\Gamma$, and equals
$\Gamma$. Finally, $K+X\cdot\nabla W$ and $K$ have the same integral over a period.
\end{proof}

\begin{lemma}\label{lem:regions}
For $i=1,2,3$ the vector field $(P,Q)$, the functions $f$ and $K$, and the region $R=R_i$ satisfy the
hypotheses of Lemma~\textup{\ref{lem:criterion}}, with some $c_i$, $\sigma_i$ and $W_i$.
\end{lemma}

\begin{proof}
Let $u$ and $v$ be $x$ and $y$, or $x$ and $y+0.051x$ if $i=1$, each rescaled to run over $[-1,1]$ on $R_i$. We take
\begin{align*}
  c_1&=\Bigl(-\frac{32283}{2500},\frac{3231141}{5000000}\Bigr),\quad
  c_2=\Bigl(-\frac{1368111}{2000000},-\frac{4851}{20000}\Bigr),\quad
  c_3=\Bigl(\frac{791799}{1000000},\frac{449561}{2000000}\Bigr),\\
  1000W_1&=-20668u+6252v-13758u^2+2817uv-7048v^2\\
  &\qquad-5083u^3-3921u^2v-2420uv^2-7443v^3,\\
  1000W_2&=6886u-42v-17599u^2-24926uv-17206v^2\\
  &\qquad+1911u^3+12415u^2v+2651uv^2+2606v^3,\\
  1000W_3&=-2173u-2537v+444u^2+839uv+1144v^2,
\end{align*}
with $\sigma_1=\sigma_2=-1$ and $\sigma_3=1$. On the boundary of $R_i$ the sign of $f$ is constant and opposite to its sign at
$c_i$, so $\Gamma_i$ is nonempty and lies in the interior. By Lemma~\ref{lem:identities}, on $\Gamma_i$ we have
\[
  \nabla f(p)\cdot(p-c_i)=-\frac{q}{y}\,(p-c_i)\wedge(P,Q),
\]
and $q/y$ has constant sign on $R_i$, so the second inequality of Lemma~\ref{lem:criterion} follows
from the first. What remains is that certain polynomials in one variable are positive on an
interval, and that two polynomials are positive on $R_i\cap C$. Each has an exact certificate, which
writes the polynomial as a positive constant plus a multiple of $f$, where allowed, and
nonnegative terms built from squares and the inequalities defining $R_i$. Section~\ref{sec:formal} says
which files hold the certificates.
\end{proof}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main}} and Corollary~\textup{\ref{cor:bound}}]
The degrees are read off, and $C$ is invariant by Lemma~\ref{lem:identities}. As $f$ is monic of
degree three in $y$, a proper factor would give a polynomial $r(x)$ with $f(x,r(x))=0$. Then $r(1)=0$, so
$r=(x-1)s$. Dividing $f(x,r(x))=0$ by $(x-1)^2$ and setting $x=1$ gives $4h(1)=0$, which is false. So $f$ is
irreducible.

The $\Gamma_i$ are limit cycles by Lemmas~\ref{lem:criterion} and~\ref{lem:regions}, and they are
disjoint because the regions are. On $\Gamma_i$ we have $f=0$ and $yq\ne0$, so
Lemma~\ref{lem:identities} gives, along solutions,
\[
  \Div(P,Q)-K=\bigl(\log|y|-\log|q|\bigr)',\qquad K=\frac{2x'}{y}+3\bigl(\log|y|\bigr)' .
\]
Over a period $\Div(P,Q)$, $K$ and $2x'/y$ thus have the same integral, which is positive by
Lemma~\ref{lem:criterion}. The corollary follows, since $1+(3-1)(3-2)/2=2$.
\end{proof}

\section{Formal verification}\label{sec:formal}

Every numbered statement is proved in Lean~4 with Mathlib, including the certificates of
Lemma~\ref{lem:regions}, from the axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. In the
\href{https://github.com/6/clank-lab/tree/three-algebraic-limit-cycles-v1/results/three-algebraic-limit-cycles}{code}
file \texttt{Challenge.lean}, a periodic orbit is the image of a nonconstant periodic solution defined for all time, and a
limit cycle is a periodic orbit with a neighborhood containing no other. An algebraic limit cycle
is a limit cycle on which some irreducible real polynomial $g$ with $Pg_x+Qg_y=Lg$, for a polynomial $L$, vanishes.
Theorem~\ref{thm:main} is \texttt{Challenge.three\_algebraic\_limit\_cycles}, with $P$, $Q$, $f$ and
the regions written out as above, and Corollary~\ref{cor:bound} is
\texttt{Challenge.cubic\_bound\_fails} and \texttt{Challenge.formula\_fails}, where the degree of a
system is the larger of the degrees of $P$ and $Q$. Lemmas~\ref{lem:singular}, \ref{lem:identities}
and~\ref{lem:regions} are \texttt{Challenge.singular\_points}, \texttt{Challenge.identities} and
\texttt{Challenge.regions}, and Lemma~\ref{lem:criterion} is \texttt{AlgebraicLimitCycles.oval\_criterion}. In the folder
\texttt{LimitCycles}, the file \texttt{Ovals.lean} holds the $c_i$, $\sigma_i$ and $W_i$ of Lemma~\ref{lem:regions}, and
\texttt{Cert1.lean}, \texttt{Cert1b.lean}, \texttt{Cert2.lean} and \texttt{Cert3.lean} hold the certificates.

The Lean proofs follow the printed ones, with two small differences. The formula for $\nabla f(p)\cdot(p-c_i)$ in the
proof of Lemma~\ref{lem:regions} and the logarithmic derivatives in the last proof are checked by direct
expansion with $f=0$, not deduced from Lemma~\ref{lem:identities}. In place of the formula for $K$ in the last
proof, Lean uses $\Div(P,Q)-2x'/y=(4\log|y|-\log|q|)'$, which combines the two printed formulas.
Lean does not check the known fact from \cite{F} about the Hessian determinant, which is used after
Lemma~\ref{lem:singular} to compare with Zhang's theorem. No numbered statement rests on it.

\end{document}